\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}

\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\co}{\operatorname{conv}}
\newcommand{\n}[1]{\lVert #1\rVert}

\hypersetup{pdfauthor={Siyuan Li},pdftitle={The sharp universal constant in nonlinear Maurey extension}}
\title{The sharp universal constant in\\ nonlinear Maurey extension}
\author{Siyuan Li}
\date{\normalsize Revised version, December 20, 2026}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
For real Banach spaces $X,Y$ with finite quadratic constants,
the nonlinear Maurey extension bound is $e(X,Y)\le S_2(X)K_2(Y)$.
More generally, $e(M,Y)\le M_2(M)K_2(Y)$ for a metric space $M$ of
Markov type two. Both bounds follow directly from earlier results of
Ma Yicen and S.~S. Ajiev together with standard Banach space duality.
We give a self-contained proof of the Banach space bound using a
scalar envelope on $X\times Y^*$ and formalize it in Lean~4.
We also give a fixed-time proof of the metric bound using harmonic
interpolation on finite networks. For nonempty data the extension
can take values in the closed convex hull of the prescribed values.
\end{abstract}

\section{The extension problem}

For a metric space $M$ and a real Banach space $Y$, let $e(M,Y)$ be
the infimum of the constants $C\ge 0$ for which every Lipschitz map
$f\colon A\to Y$, $A\subseteq M$, has an extension $F\colon M\to Y$
with $\Lip(F)\le C\Lip(f)$. We take the Lipschitz constant of a map
on at most one point to be zero. For nonzero real Banach spaces $X,Y$
we use the normalizations of \cite[(4), (6)]{NPSS}. Thus $S_2(X)$
and $K_2(Y)$ are the least positive $S$ and $K$, respectively, such
that
\begin{align}
 \n{x+h}^2+\n{x-h}^2&\le 2\n{x}^2+2S^2\n{h}^2
      &&(x,h\in X),\label{smooth}\\
 \n{y+u}^2+\n{y-u}^2&\ge 2\n{y}^2+2K^{-2}\n{u}^2
      &&(y,u\in Y).\label{convex}
\end{align}
A missing constant is interpreted as infinity. Setting $x=0$ or
$y=0$ shows that the constants are at least one. The admissible sets
are closed in $[1,\infty)$ by continuity, so finite infima are attained.

Naor, Peres, Schramm and Sheffield \cite[Theorem~2.4]{NPSS} proved
\[
 e(X,Y)\le 24S_2(X)K_2(Y).
\]
They conjectured in \cite[Section~8, item~4]{NPSS} that the factor
$24$ can be removed. The resulting inequality, stated below, and
its metric version in Theorem~\ref{general} are direct consequences
of Ma's and Ajiev's results, as explained in Section~\ref{prior}.
The first version of this paper overlooked Ma's preprint.

\begin{theorem}\label{main}
Suppose $S=S_2(X)$ and $K=K_2(Y)$ are finite. For any $A\subseteq X$
and any Lipschitz $f\colon A\to Y$ there is a map $F\colon X\to Y$
such that
\[
 F|_A=f,\qquad
 \n{F(x)-F(y)}\le SK\,\Lip(f)\n{x-y}\qquad(x,y\in X).
\]
In particular $e(X,Y)\le S_2(X)K_2(Y)$.
\end{theorem}

The identity on the real line forces the universal coefficient to be at
least one. Throughout, empty data and constant data admit constant
extensions, which also settle the cases of zero spaces. Otherwise
we divide by $\Lip(f)>0$ and rescale the extension at the end.
The infimum defining $\Lip(f)$ satisfies every pairwise inequality
by continuity.

\subsection{Relation to earlier results}\label{prior}
In a preprint dated December 2, 2026, Ma Yicen
\cite[pp.~1--2, (1) and Theorems~1--2]{Ma} uses Ball's geometric-time
Markov type $M_2^{\mathrm A}$ and linear Markov cotype
$N_2^{\mathrm{lin}}$. For a metric space $M$ and a nonzero reflexive
real Banach space $Y$, Ma's theorems give
\[
 e(M,Y)\le M_2^{\mathrm A}(M)N_2^{\mathrm{lin}}(Y)
 \le M_2^{\mathrm A}(M) M_2^{\mathrm A}(Y^*)
 \le M_2(M)M_2(Y^*).
\]
The first bound holds for the extension itself whenever both factors
are finite. The last step follows by averaging the fixed-time estimate
\eqref{mt} over an independent geometric time of mean $s>0$.
The time-zero term vanishes.

For a nonzero Banach space $E$ with $S=S_2(E)<\infty$,
Ajiev's estimate \cite[Definition~9.4 and Theorem~9.4(a)]{A}
gives $M_2(E)\le S$. To check the normalization, for $u,v\in E$,
\[
 t\longmapsto \n{v+t(u-v)}^2-S^2t^2\n{u-v}^2
\]
is continuous and midpoint concave by \eqref{smooth}, hence concave.
At $0<\mu<1$, this gives
\[
 \mu\n{u}^2+(1-\mu)\n{v}^2
 \le \n{\mu u+(1-\mu)v}^2+S^2\mu(1-\mu)\n{u-v}^2 .
\]
Thus in \cite[Definition~2.16]{AI} we can take $q=2$ and
$h_s(\mu)=S^2$. The constant in \cite[Theorem~9.4(a)]{A} becomes
$\big(\inf_{0<\mu\le1/2}S^2/(1-\mu)\big)^{1/2}=S$.
Lemma~\ref{centered} below proves this estimate directly.

By duality, \eqref{convex} implies reflexivity of $Y$ and
$S_2(Y^*)\le K$ as recalled in Section~\ref{sec:envelope}.
Applying Ajiev's estimate to $Y^*$ in the preceding chain gives
the metric bound $M_2(M)K$. Taking $M=X$ and applying it again
to $X$ gives the bound of Theorem~\ref{main}.
The range assertion in Theorem~\ref{general} also follows from
Ma's proof \cite[Section~3, pp.~3--4]{Ma}. His finite extensions
take values in the convex hull of the data. In the reflexive case,
intersecting the balls in the compactness argument with the weakly
closed convex hull preserves both compactness and finite feasibility.

\subsection{The two proofs}
The first proof adapts the Hilbert space construction of Azagra, Le Gruyer
and Mudarra \cite[Theorem~2]{ALM}. The envelope argument is a midpoint
version of the insertion arguments of Kry\v{s}tof
\cite[Theorem~3.1]{K} and Azagra and Mudarra
\cite[Lemmas~3.3--3.4]{AM}. We keep separate bounds for horizontal
and vertical increments. A rectangle estimate then controls exactly
the part of the derivative that defines the extension.

Ball's extension theorem is recorded in \cite[Theorem~2.2]{NPSS}
with the bound $6M_2(M)K_2(Y)$. Ajiev \cite[Remark~9.5(a)]{A}
reports the factor $6$ for the $L_p$ to $L_q$ problem.
Our second proof gives the metric bound above by adding holding
weights at the prescribed vertices and estimating the drift over
a fixed number of steps. It shares harmonic interpolation and
convex separation with Ma's network argument
\cite[Section~3]{Ma}, which uses an Abel kernel and a trace
Laplacian. See also \cite[Section~7]{Basso} for separation in
finite extension problems. Neither proof below requires the
estimates cited in Section~\ref{prior} as inputs.

\section{An envelope on a product space}\label{sec:envelope}

\subsection{Duality}
Put $Z=Y^*$. We first establish
\begin{equation}\label{dual}
 \n{z+v}^2+\n{z-v}^2\le 2\n{z}^2+2K^2\n{v}^2
 \qquad(z,v\in Z).
\end{equation}
For $w\in Z$ we have
$\n{w}^2=\sup_{b\in Y}(2w(b)-\n{b}^2)$.
Indeed the upper bound follows by completing the square. For the
reverse bound take $b$ equal to $\n{w}$ times a unit vector on which
$w$ is arbitrarily close to its norm. Use $b=0$ for $w=0$.
For $z+v$ and $z-v$ take the two independent arguments to be
$y+u$ and $y-u$. Their joint supremum gives \eqref{dual}, since
\begin{align*}
 4z(y)+4v(u)-\n{y+u}^2-\n{y-u}^2
 &\le 4z(y)+4v(u)-2\n{y}^2-2K^{-2}\n{u}^2\\
 &\le 2\n{z}^2+2K^2\n{v}^2 .
\end{align*}

We will use the surjectivity of the evaluation isometry
$J\colon Y\to Z^*$, where $Jy(z)=z(y)$. Here is a direct argument.
For $\ell\in Z^*$ of norm one and $0<t<1$, choose unit vectors
$z\in Z$ and $y\in Y$ in succession with
$\ell(z)>1-t^2$ and $z(y)>1-t^2$. For every unit $v\in Z$,
\begin{align*}
 2-2t^2+t(\ell(v)-v(y))
 &\le \ell(z+tv)+(z-tv)(y)\\
 &\le \n{z+tv}+\n{z-tv}\le 2+K^2t^2 .
\end{align*}
The last step uses $2r\le1+r^2$ and \eqref{dual}. Testing also
$-v$ gives $\n{\ell-Jy}\le (K^2+2)t$. By Hahn--Banach, $J$ is
isometric, so $J(Y)$ is closed by completeness. Letting $t$ decrease
to zero and using homogeneity proves that $Y$ is reflexive.

\subsection{Two barriers and a maximal minorant}
Fix a nonempty $A$ and a $1$-Lipschitz map $f\colon A\to Y$.
For $p=(x,z)$ and $d=(h,v)$ in $X\times Z$ put
\[
 Q(d)=S^2\n{h}^2+K^2\n{v}^2,\qquad
 \Delta_d^2 g(p)=g(p+d)+g(p-d)-2g(p).
\]
For each $a\in A$ define
\[
 P_a^\pm(x,z)=z(f(a))\ \pm\ \tfrac12(\n{x-a}^2+\n{z}^2).
\]
Every lower barrier lies below every upper barrier. Indeed, for $a,b\in A$,
\[
 z(f(a)-f(b))\le \n{z}(\n{x-a}+\n{x-b})
 \le \n{z}^2+\tfrac12(\n{x-a}^2+\n{x-b}^2).
\]
By \eqref{smooth} and \eqref{dual},
$\Delta_d^2P_a^+\le Q(d)$ and $\Delta_d^2P_a^-\ge -Q(d)$.

Let $\mathcal C$ consist of all real-valued functions $g$ on
$X\times Z$ satisfying
\[
 g\le P_a^+\quad(a\in A),\qquad
 2g(p)\le g(p+d)+g(p-d)+Q(d)\quad(p,d\in X\times Z).
\]
Every $P_a^-$ belongs to this family. The pointwise supremum
$G(p)=\sup_{g\in\mathcal C}g(p)$ is therefore finite everywhere and
$P_a^-\le G\le P_a^+$ for every $a$. Moreover, $G\in\mathcal C$.
To see this, replace $g$ by $G$ on the right of the defining inequality
and then take the supremum on the left.

For fixed $d$ consider
\[
 H(p)=\tfrac12\big(G(p+d)+G(p-d)-Q(d)\big).
\]
The bound on $\Delta_d^2P_a^+$ gives $H\le P_a^+$ for all $a$.
For any $e$ we have
\[
 \Delta_e^2 H(p)
 =\tfrac12\big(\Delta_e^2G(p+d)+\Delta_e^2G(p-d)\big)
 \ge -Q(e).
\]
Thus $H\in\mathcal C$ and $H\le G$. This proves the two estimates
\begin{equation}\label{both}
 |\Delta_d^2G(p)|\le Q(d),\qquad
 |G(a,z)-z(f(a))|\le\tfrac12\n{z}^2\quad(a\in A).
\end{equation}

\subsection{Vertical slopes}
Define, for $n\ge0$,
\[
 D_n(x,z)=2^n\big(G(x,2^{-n}z)-G(x,0)\big).
\]
Taking $p=(x,2^{-n-1}z)$ and $d=(0,2^{-n-1}z)$ in \eqref{both} gives
\[
 |D_{n+1}(x,z)-D_n(x,z)|\le 2^{-n-2}K^2\n{z}^2 .
\]
The bound is summable, so $D(x,z)=\lim_n D_n(x,z)$ exists.
At $a\in A$ we have $G(a,0)=0$ and
$|D_n(a,z)-z(f(a))|\le 2^{-n-1}\n{z}^2$. Thus $D(a,z)=z(f(a))$.
For every $x$, the function $D(x,\cdot)$ is additive. Indeed,
\eqref{both} gives
\[
 |D_n(x,z+v)+D_n(x,z-v)-2D_n(x,z)|\le 2^{-n}K^2\n{v}^2 .
\]
The limit satisfies the midpoint identity and vanishes at zero.
Taking $v=z$ first gives doubling, and applying the identity at
$(z+v)/2$ with increment $(z-v)/2$ gives additivity.

\subsection{The mixed estimate}
The mixed difference
\[
 R(x,y,z)=G(x,z)-G(x,0)-G(y,z)+G(y,0)
\]
is the difference of the two second differences at
$((x+y)/2,z/2)$ with increments $((x-y)/2,\pm z/2)$.
Consequently
\[
 |R(x,y,z)|\le\tfrac12\big(S^2\n{x-y}^2+K^2\n{z}^2\big).
\]
Subdivide the segment from $y$ to $x$ into $2^n$ equal parts and
apply this estimate on each part with vertical increment $2^{-n}z$.
The signed mixed differences telescope. Multiplying the resulting
bound by $2^n$ gives
\[
 |D_n(x,z)-D_n(y,z)|
 \le\tfrac12\big(S^2\n{x-y}^2+K^2\n{z}^2\big).
\]
In the limit the additive function $d(z)=D(x,z)-D(y,z)$ is bounded
on the unit ball, hence continuous and real linear. Indeed if the
bound is $B$, then $\n{z}\le 1/m$ implies $|d(z)|\le B/m$ for
positive integers $m$, and rational homogeneity extends by continuity.
For $x\ne y$ and $z\ne0$ apply the limit bound to $tz$ with
$t=S\n{x-y}/(K\n{z})$ and divide by $t$. Including the trivial cases,
\begin{equation}\label{mixed}
 |D(x,z)-D(y,z)|\le SK\n{x-y}\n{z}.
\end{equation}

Taking $y=a\in A$ shows that $D(x,\cdot)$ belongs to $Z^*$, since
$D(a,\cdot)=Jf(a)$. Define $F(x)$ by $JF(x)=D(x,\cdot)$.
Surjectivity and isometry of $J$ give existence and uniqueness,
$F|_A=f$, and $\Lip(F)\le SK$ by \eqref{mixed}. This proves
Theorem~\ref{main} for the entire set $A$ at once.

\section{Extension from spaces of Markov type two}\label{sec:markov}

Let $M_2(M)$ be the least $T\ge 1$ such that every stationary reversible
Markov chain $(Z_k)$ on a finite set $V$, every map $x\colon V\to M$
and every positive integer $n$ satisfy
\begin{equation}\label{mt}
 \E d(x_{Z_n},x_{Z_0})^2
 \le nT^2 \E d(x_{Z_1},x_{Z_0})^2 .
\end{equation}
Here $d$ denotes the distance in $M$. A chain is stationary and
reversible if it starts with a probability vector $\pi$ and its
transition matrix $P$ satisfies $\pi_iP_{ij}=\pi_jP_{ji}$.
This identity makes a finite trajectory and its reversal equal in law.
As before, a finite infimum is admissible.

\begin{theorem}\label{general}
Let $M$ be a metric space with $T=M_2(M)<\infty$ and suppose
\eqref{convex} holds. For every nonempty $A\subseteq M$, each
$1$-Lipschitz $f\colon A\to Y$ admits an extension
\[
 F\colon M\to\overline{\co} f(A),\qquad \Lip(F)\le TK.
\]
In particular $e(M,Y)\le M_2(M)K_2(Y)$ when $K_2(Y)<\infty$.
\end{theorem}

The proof uses fixed finite trajectories. We first record the
estimate on the source that recovers Theorem~\ref{main} from
Theorem~\ref{general}.

\subsection{Centering only the interior steps}
\begin{lemma}\label{centered}
Under \eqref{smooth}, if $g$ is a finitely supported $X$-valued
random variable with mean $m$, then for every $a\in X$,
\begin{equation}\label{center}
 \E\n{a+g-m}^2\le \n{a}^2+S^2\E\n{g}^2.
\end{equation}
Consequently $M_2(X)\le S$.
\end{lemma}

\begin{proof}
Set $b=a-m$, $C=S^2\E\n{g}^2$, and
$\phi(t)=\E\n{b+tg}^2-Ct^2$. By \eqref{smooth} this function is
midpoint concave, and continuity makes it concave. For $s>0$,
Jensen's inequality and convexity of the squared norm give
\[
 \phi(-s)\ge \n{b-sm}^2-Cs^2
 \ge (1+s)\n{b}^2-s\n{a}^2-Cs^2 ,
\]
since $(1+s)b=(b-sm)+sa$. Concavity yields
$(1+s)\phi(0)\ge\phi(-s)+s\phi(1)$. Combining these inequalities
and letting $s\downarrow0$ gives $\phi(1)\le\n{a}^2$, as required.

For \eqref{mt} with values $x_i\in X$, write $g_{ij}=x_j-x_i$ and
$m_i=\sum_jP_{ij}g_{ij}$. Form
\[
 W=x_{Z_n}-x_{Z_0}-\sum_{k=1}^{n-1}m_{Z_k}.
\]
The first increment is $g_{Z_0 Z_1}$. For $1\le k<n$ add
$g_{Z_k Z_{k+1}}-m_{Z_k}$ to the current sum. Conditional on
$Z_0,\ldots,Z_k$, \eqref{center} bounds the increase in expected
squared norm by $S^2$ times the conditional second moment of
$g_{Z_k Z_{k+1}}$. Stationarity and $S\ge1$ therefore give
\[
 \E\n{W}^2\le nS^2\E\n{x_{Z_1}-x_{Z_0}}^2.
\]
On the reversed path the sum of interior drifts is unchanged, so
$x_{Z_n}-x_{Z_0}=(W-W^{\rm rev})/2$. Convexity of the squared norm
and reversal invariance give \eqref{mt} with $T=S$.
\end{proof}

\subsection{A weighted estimate for harmonic interpolation}
We prove Theorem~\ref{general}. First take a finite set $V\subset M$
of at least two points and a nonempty boundary $B\subseteq V\cap A$.
Give distinct vertices symmetric weights $c_{ij}=c_{ji}>0$ and put
$c_{ii}=0$, $d_i=\sum_j c_{ij}$. Write
\[
 E_M=\sum_{i,j\in V}c_{ij}d(i,j)^2,\qquad
 E_h=\sum_{i,j\in V}c_{ij}\n{h_i-h_j}^2
\]
for the energy of the given metric and that of a map $h\colon V\to Y$.
Both sums count each pair twice. Let $h$ be the harmonic interpolation
\[
 h_i=f(i)\quad(i\in B),\qquad
 d_i h_i=\sum_j c_{ij}h_j\quad(i\notin B).
\]
It exists in the compact convex hull $C_B=\co f(B)$. Indeed the update
of all interior values by the displayed averages is a contraction in
the supremum norm, since $\max_{i\notin B}\sum_{j\notin B}c_{ij}/d_i<1$
when there is an interior. Starting in $C_B$ keeps all iterates there.
Our claim is
\begin{equation}\label{energy}
 E_h\le K^2T^2 E_M .
\end{equation}

For $R>0$ add a loop of weight $R$ at each boundary vertex.
Let $\pi_i=d_i+R\mathbf{1}_{i\in B}$ and use transitions
$P_{ij}=c_{ij}/\pi_i$ for $i\ne j$, completing each row with a
holding probability. We integrate against the stationary reversible
path measure with initial masses $\pi_i$, writing $\E_R$ for this
unnormalized integral. Multiplication by $\sum_i\pi_i$ converts
\eqref{mt} to this convention. Neither energy depends on $R$, and the
mean increment $\mu_i=\sum_jP_{ij}(h_j-h_i)$ vanishes off $B$.
In particular
\begin{equation}\label{drift}
 D_R^2:=\sum_i\pi_i\n{\mu_i}^2
 =\sum_{i\in B}\frac{\n{\sum_j c_{ij}(h_j-h_i)}^2}{d_i+R}
 \longrightarrow 0 .
\end{equation}

To see how the energy enters, for $u\in Y$ choose a norming functional
and multiply it by $2\n{u}$, obtaining $\lambda_u\in Y^*$ with
$\n{\lambda_u}=2\n{u}$ and $\lambda_u(u)=2\n{u}^2$.
Use $\lambda_0=0$. For every $v\in Y$,
\begin{equation}\label{support}
 \n{u+v}^2\ge\n{u}^2+\lambda_u(v)+K^{-2}\n{v}^2.
\end{equation}
Indeed, $\psi(t)=\n{u+tv}^2-K^{-2}t^2\n{v}^2$ is convex by
\eqref{convex} and continuity. The bound
$\n{u+tv}^2\ge\n{u}^2+t\lambda_u(v)$ follows by completing the square.
Thus $(\psi(t)-\psi(0))/t\ge\lambda_u(v)-tK^{-2}\n{v}^2$ for $t>0$.
Compare with the slope at $t=1$ and let $t\downarrow0$.

Write $U_k=h_{Z_k}-h_{Z_0}$. Applying \eqref{support} to $U_k$ and the
next increment, conditioning on the past and integrating, we get
\begin{align*}
 \E_R\n{U_{k+1}}^2
 &\ge \E_R\n{U_k}^2+K^{-2}E_h
         -2\E_R\big[\n{U_k}\n{\mu_{Z_k}}\big]\\
 &\ge \E_R\n{U_k}^2+K^{-2}E_h-2k\sqrt{E_h}\,D_R .
\end{align*}
Here each step has integrated squared norm $E_h$ by stationarity.
The triangle inequality in $L_2$ gives
$(\E_R\n{U_k}^2)^{1/2}\le k\sqrt{E_h}$, and we used Cauchy--Schwarz.
Summing up to time $n$ yields
\[
 nK^{-2}E_h-n(n-1)\sqrt{E_h}\,D_R\le \E_R\n{U_n}^2 .
\]
When both endpoints belong to $B$, $\n{U_n}\le d(Z_n,Z_0)$.
The remaining trajectories have mass at most
$2\sum_{i\notin B}d_i$ by stationarity. Thus \eqref{mt}, applied to
the inclusion of $V$ in $M$, gives
\[
 \E_R\n{U_n}^2\le nT^2E_M+
 2\operatorname{diam}(C_B)^2\sum_{i\notin B}d_i.
\]
For each fixed $n$ let $R\to\infty$ in the combined inequalities
using \eqref{drift}. Now divide by $n$ and let $n\to\infty$.
This proves \eqref{energy}.

\subsection{Simultaneous bounds and the whole domain}
For the unordered pairs in $V$, consider the set of vectors
$(t_{ij})_{i<j}$ for which some map $h\colon V\to C_B$ agreeing
with $f$ on $B$ satisfies $\n{h_i-h_j}^2\le t_{ij}$ for every pair.
Fix any order on $V$. This set is convex by convexity of the squared
norm. It is the sum of a compact set and the nonnegative orthant,
hence closed. If the vector $(K^2T^2d(i,j)^2)_{i<j}$ lay outside,
strict separation would give a linear functional taking a strictly
smaller value there than its infimum over the set. Its coefficients
are nonnegative by upward closure. They can be made strictly positive
by adding a small common number, since all coordinates in the set
are nonnegative and the gap is strict. Using these coefficients as
symmetric edge weights contradicts \eqref{energy}. We have proved
simultaneous extension on $V$, also immediate when $V$ is a singleton.

Fix $a_0\in A$ and put $C=\overline{\co} f(A)$. For each $x\in M$ take
the weakly compact set
\[
 C\cap\{y\in Y:\n{y-f(a_0)}\le TK d(x,a_0)\}.
\]
Indeed $Y$ is reflexive by the duality argument of
Section~\ref{sec:envelope}, so closed balls are weakly compact by
Banach--Alaoglu, and closed convex sets are weakly closed by separation.
The product of these sets is compact by Tychonoff's theorem.
Every prescribed-value constraint and every pairwise Lipschitz bound
is weakly closed in the corresponding coordinates. Any finite list
of constraints is feasible by taking the points involved together
with $a_0$ as $V$ and $B=V\cap A$. Fill unused coordinates with
$f(a_0)$. Compactness gives all constraints at once. This proves
Theorem~\ref{general} and, by Lemma~\ref{centered}, gives the second
proof of Theorem~\ref{main}.

\section{The Lebesgue space bound}

\begin{corollary}
For arbitrary measure spaces and real-valued functions,
\[
 e(L_p,L_q)\le\sqrt{\frac{p-1}{q-1}}
 \qquad(2\le p<\infty,\quad 1<q\le2).
\]
\end{corollary}

\begin{proof}
We recall the relevant norm estimates to make the constants explicit.
For $2<r<\infty$ and simple $L_r$ functions $x,h$, put $w=x+th$.
Where $\n{w}_r>0$, differentiation gives
\[
 \frac{d^2}{dt^2}\n{w}_r^2
 \le 2(r-1)\n{w}_r^{2-r}\int |w|^{r-2}|h|^2
 \le 2(r-1)\n{h}_r^2 .
\]
Indeed the outer function $s^{2/r}$ in
$(\int|w|^r)^{2/r}$ has nonpositive second derivative, and the last
step is H\"older's inequality. If $w$ vanishes in $L_r$ at some $t_0$,
the whole function is $(t-t_0)^2\n{h}_r^2$, giving the same bound.
Subtracting $(r-1)t^2\n{h}_r^2$ now gives a concave function.
The midpoint inequality at $t=\pm1$ and density prove
\eqref{smooth} with $S^2=r-1$. For $r=2$ use the parallelogram law.

For $r=q/(q-1)$ set $c=r-1$. If $y,u\in L_q$ and $z,v\in L_r$,
dual pairing and the estimate just proved give
\begin{align*}
 \n{y+u}_q^2+\n{y-u}_q^2
 &\ge 4\int yz+4\int uv-\n{z+v}_r^2-\n{z-v}_r^2\\
 &\ge 4\int yz+4\int uv-2\n{z}_r^2-2c\n{v}_r^2 .
\end{align*}
Taking the supremum over $z,v$ yields
$2\n{y}_q^2+2c^{-1}\n{u}_q^2$. Indeed a nonzero $y$ is normed by
$\operatorname{sgn}(y)|y|^{q-1}/\n{y}_q^{q-1}$ in $L_r$, and
likewise for $u$. Thus \eqref{convex} holds with $K^2=c=1/(q-1)$.
Apply Theorem~\ref{main}.
\end{proof}

\section*{Scope of the Lean formalization}
The accompanying Lean~4 project proves Theorem~\ref{main}
and verifies sharpness of the universal coefficient on the real line.
It uses the envelope construction of Section~\ref{sec:envelope}
with the given real norms and arbitrary subsets. In the formal proof
of \eqref{mixed}, rational dilations give a quadratic inequality which
extends to all real parameters by continuity of the polynomial. Its
discriminant yields the product bound. The Markov type argument,
the convex hull conclusion and the separate calculation of
the $L_p$ constants are paper proofs. The formal proof is independent
of the derivation from Ma and Ajiev in Section~\ref{prior}.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs, drafted the
manuscript, wrote the Lean code and performed internal AI reviews.
No independent human peer review is claimed.


\begin{thebibliography}{9}
\bibitem{AI} S.~S. Ajiev,
\emph{H\"older analysis and geometry on Banach spaces: homogeneous
homeomorphisms and commutative group structures, approximation and
Tzar'kov's phenomenon. Part I},
Eurasian Math. J. \textbf{5} (2014), no.~1, 7--60.
\href{https://emj.enu.kz/index.php/main/article/download/561/365/902}{Definition~2.16, p.~28}.

\bibitem{A} S.~S. Ajiev,
\emph{H\"older analysis and geometry on Banach spaces: homogeneous
homeomorphisms and commutative group structures, approximation and
Tzar'kov's phenomenon. Part II},
Eurasian Math. J. \textbf{5} (2014), no.~2, 7--51.
\href{https://www.mathnet.ru/eng/emj155}{MathNet, pp.~27--28}.

\bibitem{ALM} D. Azagra, E. Le Gruyer and C. Mudarra,
\emph{Kirszbraun's theorem via an explicit formula},
\href{https://arxiv.org/pdf/1810.10288v3}{arXiv:1810.10288v3}, 2020.

\bibitem{AM} D. Azagra and C. Mudarra,
\emph{$C^{1,\omega}$ extension formulas for $1$-jets on Hilbert spaces},
\href{https://arxiv.org/pdf/1912.13317v7}{arXiv:1912.13317v7}, 2021.

\bibitem{Basso} G. Basso, \emph{Lipschitz extensions to finitely many points},
Anal. Geom. Metr. Spaces \textbf{6} (2018), 174--191.
\href{https://doi.org/10.1515/agms-2018-0010}{doi:10.1515/agms-2018-0010}.

\bibitem{K} V. Kry\v{s}tof, \emph{Generalized versions of Ilmanen lemma:
Insertion of $C^{1,\omega}$ or $C^{1,\omega}_{\mathrm{loc}}$ functions},
Comment. Math. Univ. Carolin. \textbf{59} (2018), 223--231.
\href{https://dml.cz/dmlcz/147254}{DML-CZ, p.~227}.

\bibitem{Ma} Ma Yicen,
\emph{A sharp Markov type--cotype dual estimate and Lipschitz extension},
Zenodo preprint, December 2, 2026.
\href{https://doi.org/10.5281/zenodo.24750963}{doi:10.5281/zenodo.24750963}.

\bibitem{NPSS} A. Naor, Y. Peres, O. Schramm and S. Sheffield,
\emph{Markov chains in smooth Banach spaces and Gromov hyperbolic metric spaces},
\href{https://arxiv.org/pdf/math/0410422v1}{arXiv:math/0410422v1}, 2004.
Published in Duke Math. J. \textbf{134} (2006), 165--197.
\href{https://doi.org/10.1215/S0012-7094-06-13415-4}{doi:10.1215/S0012-7094-06-13415-4}.
\end{thebibliography}
\end{document}